\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathpazo}

\usepackage{microtype}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.72in,top=1.14in,
            headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{enumitem,booktabs,fancyhdr,xcolor}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{ink}{RGB}{28,64,85}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Inverting a Truncated Power Series in Its Own Array},pdfauthor={Kai Cheung},pdfsubject={One-array inversion with the inverse of the constant coefficient supplied}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt,leftmargin=*}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Inverting a Truncated Power Series\\[4pt] in Its Own Array\par}
\vspace{13pt}
{\large Kai Cheung\par}
\vspace{2pt}
{\itshape ESG-i Research\par}
\vspace{2pt}
{\small\href{mailto:kai.cheung@esg-i.com}{\texttt{kai.cheung@esg-i.com}}\par}
\vspace{4pt}
{\small Lean proof \enspace$\cdot$\enspace \href{https://github.com/tech-esg-i/reciprocal}{\texttt{github.com/tech-esg-i/reciprocal}}\par}
\vspace{2pt}
{\footnotesize Preprint \enspace$\cdot$\enspace \doiurl{10.5281/zenodo.25934771} \enspace$\cdot$\enspace
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\end{center}
\vspace{4pt}
\begin{abstract}
\noindent
Computing the reciprocal of a power series one coefficient at a time
poses a storage problem. Writing the next answer can erase an input
needed for all subsequent answers. We show how to overwrite the
$n$ input coefficients using a constant number of extra registers.
This answers Grenet's Open Problem~4.1 for normalized series over a
commutative ring with identity, and for all invertible series when
the inverse of the constant coefficient is supplied. Our first pass
cancels successive coefficients and saves the factors that performed
the cancellations. A reverse pass multiplies the factors in the same
array. Grouping the cancellations into blocks gives a uniform algorithm
using $O(n^{\log_2 3})$ ring operations. Over $\mathbb Q$, a separate
reduction turns division-free multiplication circuits of size
$O(s\Phi(s))$ into one-array inversion programs of cost
$O(n(1+\log n)\Phi(n))$ for every nondecreasing $\Phi\ge1$.
These programs may depend on $n$. They borrow occupied input cells
and restore their contents after each use.
\end{abstract}

\section{The question and the answer}\label{sec:intro}

Suppose the four entries of an array are $(1,-1,0,0)$. Read them as
the coefficients of $1-x$ in order of increasing degree. Its reciprocal,
to the same precision, has coefficients $(1,1,1,1)$, since
\[
             (1-x)(1+x+x^2+x^3)=1-x^4.
\]
The term $-x^4$ falls outside the four positions we keep. In general,
at precision $n$ the reciprocal of $f$ is the unique $g$ of degree
less than $n$ for which $fg\equiv1\pmod{x^n}$, if such a $g$ exists.

Let $R$ be a commutative ring with identity, let $n\ge1$, and write
$f=\sum_{j=0}^{n-1}f_jx^j$ in $R[x]/(x^n)$. The constant coefficient
equation is $f_0g_0=1$, so $f_0$ must be a unit. Conversely, if
$u=f_0^{-1}$, the remaining equations determine one coefficient at a time,
\[
 g_0=u,\qquad g_j=-u\sum_{i=1}^{j} f_i g_{j-i}\quad(1\le j<n).
\]
This proves existence and uniqueness. It also explains why a
straightforward implementation keeps two arrays. Even in the example
above, writing $g_1=1$ over $f_1=-1$ would make the next step use the
wrong sign. By the time we compute $g_{n-1}$, the sum may still use
every nonconstant input coefficient.

\medskip
\noindent\textbf{Grenet's Open Problem 4.1.}
In his study of space-constrained polynomial computation,
Grenet~\cite[Open Problem~4.1]{gren} asks whether the assignment
\[
                  f\ \longleftarrow\ f^{-1}\pmod{x^n}
\]
can be carried out in place, even without a requirement on its speed.
The input coefficients occupy the entire available length-$n$ array.
Only a constant number of additional registers is available.

\begin{theorem}[One-array inversion]\label{thm:main}
Let $f\in R[x]/(x^n)$ and let $u\in R$ satisfy $u f_0=1$.
A uniform algorithm takes the $n$ coefficients of $f$ in one array
and $u$ in a scalar register. It replaces the array by the coefficients
of $f^{-1}\bmod x^n$ using $O(n^{\log_2 3})$ additions, subtractions
and multiplications in $R$, a constant number of extra ring registers
and a constant number of index words of $O(\log(2n))$ bits each.
When $f_0=1$, the algorithm takes $u=1$ without an additional input.
\end{theorem}

The way out of the dependency in the recurrence is to change what
an occupied cell means. We eliminate a coefficient of the current
series, so that its new value is known to be zero. The cell is then
free to remember how we eliminated it. The information saved this
way suffices to construct the reciprocal in reverse order.

Section~\ref{sec:scalar} gives the elementary algorithm. It settles
existence by itself. Sections~\ref{sec:block}--\ref{sec:kar} address
the cost of grouping the eliminations while respecting every storage
boundary. Section~\ref{sec:circuits} asks a different question. If we
know only the size of an ordinary multiplication circuit, how fast a
one-array inversion program can we deduce?

\subsection{Storage and the scalar convention}

Ring elements are atomic. Each index word can store an array address
or an integer of magnitude polynomial in $n$. We count the working
registers of subroutines, including those used to remember where control
must return. We count neither coefficient bit lengths nor the fixed
instructions of a program as working storage. The array need not have
a spare cell, even when $n$ is odd. Operation counts below measure
ring arithmetic. We bound the size of the indices but do not charge
the time spent calculating addresses or decoding a path.

We use the word-size interpretation of \cite[Definition~2.1.4]{gren}.
We interpret the logarithmic restriction on a pointer as a bound on
its bit length, so that the initial size $n$ itself fits. If tests
are limited to ring registers, first test whether $1=0$ and halt
immediately in that case. Otherwise, for pointers $a,b$, write
$a\mathbin{\dot{-}} b=\max(0,a-b)$. Then
$1\mathbin{\dot{-}}(1\mathbin{\dot{-}}(a\mathbin{\dot{-}} b))$
is zero if $a\le b$ and one otherwise. Using this as an offset into
two extra ring cells containing zero and one implements the comparison.

For a general unit $f_0$, we allow one scalar inversion, or equivalently
take its value as given. This convention is worth making explicit.
Grenet's discussion of field operations and his series division
algorithm use scalar division, whereas the ring instructions in the
formal machine definition~\cite[Definition~2.1.4]{gren} include only
addition, subtraction and multiplication as arithmetic operations.
At $n=1$ the whole problem is scalar inversion. Over $\mathbb Q$, for
example, starting from integer inputs and finitely many fixed rational
constants, ring operations cannot introduce a new prime into a
denominator. Thus even tests and branching do not allow a single such
program to invert every nonzero integer. The normalized case of our
result uses only the ring instructions.

Let $F=uf$. Store $u$ in cell zero and multiply each nonconstant
coefficient by $u$. Throughout both passes the \emph{logical}
constant of $F$ is one, whereas the \emph{physical} content of cell
zero is $u$. Neither pass needs to read cell zero. At the end,
multiply the nonconstant coefficients once more by $u$, since
$f^{-1}=uF^{-1}$. Cell zero already contains the right answer.
For $n=1$ only the initial assignment is needed.

\subsection{Earlier algorithms}

The output array in an algorithm with read-only input can supply
substantial temporary storage. Giorgi, Grenet and Roche~\cite[Algorithm~1]{ggr}
use this distinction to compute a reciprocal efficiently. Their procedure
has access to the original series as the answer grows. Identifying the
two arrays would require a separate proof that overwritten coefficients
are no longer needed. Accumulating products, where the target may already
contain useful data, were studied in detail by Dumas and
Grenet~\cite{dg}. We shall use precisely specified disjoint ranges of
that kind inside a single array.

The two scalar recurrences behind our first algorithm occur in the
work of Gingold, Gould and Mays~\cite[eqs.~(18)--(21)]{ggm} and of
Gingold and Knopfmacher~\cite[eqs.~(2.5) and (3.8)]{gk}. Their triangular
arrays describe power product expansions. We explain the correspondence
below. The issue addressed here is how to keep just the data needed
for the next step, and how to retain this property when replacing
scalar updates by fast polynomial products.

\section{Two passes through the coefficients}\label{sec:scalar}

Consider the first cancellation. If $F=1+ax+bx^2+\cdots$, then
$F(1-ax)=1+(b-a^2)x^2+\cdots$. We have no reason to write the
zero coefficient of $x$ back to the array. Leaving $a$ there records
the factor $1-ax$. Repeating this step produces $c_1,\ldots,c_{n-1}$
such that
\begin{equation}\label{eq:product}
             F\prod_{i=1}^{n-1}(1-c_i x^i)=1\pmod{x^n}.
\end{equation}
At step $i$, the residual on the left with only the first $i-1$
factors included is $1+c_i x^i+O(x^{i+1})$. Here $O(x^j)$ denotes
a multiple of $x^j$. Multiplication by $1-c_i x^i$ eliminates degree
$i$. From now on that coefficient of the residual is known to be zero.
We can therefore leave $c_i$ in the cell it already occupies.
After the last cancellation we have the factors of the answer.
Their product can be formed by consuming the stored values in reverse.

\begin{center}
\begin{minipage}{0.95\linewidth}
\hrule\smallskip
\textbf{Algorithm 1.} Normalized reciprocal in the array $A[0:n)$.
\smallskip\hrule\smallskip
\begin{tabbing}
\hspace{1.5em}\=\hspace{1.5em}\=\hspace{1.5em}\=\kill
\textbf{for} $i=1,\ldots,n-1$ \textbf{do}\\
\> \textbf{for} $j=n-1,\ldots,2i$ \textbf{downwards do}\\
\>\> $A[j]\gets A[j]-A[i]\,A[j-i]$\\[3pt]
\textbf{for} $i=n-1,\ldots,1$ \textbf{downwards do}\\
\> \textbf{for} $j=n-1,\ldots,2i+1$ \textbf{downwards do}\\
\>\> $A[j]\gets A[j]-A[i]\,A[j-i]$\\
\> $A[i]\gets -A[i]$
\end{tabbing}
\hrule\smallskip
\small Both endpoints of a loop are included. A descending loop whose
first index is smaller than its last has no iterations. Cell zero is reserved.
\end{minipage}
\end{center}

\begin{proposition}\label{prop:scalar}
Algorithm~1 computes the nonconstant coefficients of $F^{-1}$.
The two inner loops together perform exactly $(n-1)(n-2)/2$
multiply-subtract updates. With an array update
$A[j]\gets A[j]-A[i]A[j-i]$ and in-place negation as elementary
instructions, the normalized algorithm requires no auxiliary
coefficient cell between instructions.
\end{proposition}
\begin{proof}
Immediately before the forward step $i$, cells $1$ through $i-1$
contain the factors' coefficients $c_h$ and the suffix satisfies
\begin{equation}\label{eq:fwd}
 F\prod_{h<i}(1-c_h x^h)=1+\sum_{j=i}^{n-1} A[j]x^j\pmod{x^n}.
\end{equation}
This holds initially by normalization. Put $c_i=A[i]$. After multiplying
by $1-c_i x^i$, the cross terms from the nonconstant part start at $2i$.
For $j\ge2i$ we need the old $A[j-i]$, which is still available because
the updates descend. Cell $i$ remains untouched. This proves the invariant
for the next step and hence~\eqref{eq:product}.

Before the backward step $i$ the inductive assertion is
\[
 \prod_{h>i}(1-c_h x^h)=1+\sum_{j=i+1}^{n-1} A[j]x^j\pmod{x^n}.
\]
It holds initially for the empty product. The first possible cross term
now has degree $i+(i+1)$. In particular at degree $2i$ the multiplier
would be a logical zero, although the physical cell $i$ contains $c_i$.
This accounts for the different lower endpoint in the second loop.
Writing $-c_i$ completes the multiplication. At the end
\eqref{eq:product} identifies the result.

For $n\ge 3$ the positive loop lengths, interleaved by increasing $i$,
are $n-2,n-3,\ldots,1$. For $n=1,2$ there are no such updates.

For storage, fix an outer index $i$. Every inner destination satisfies
$j\ge 2i>i$. The factor $c_i$ therefore stays in $A[i]$ throughout
the inner loop. Even when $j=2i$, both multiplicands can be read
from that same cell before the write to $A[2i]$. In the reverse
pass the negation overwrites $A[i]$ only after its last use as a factor.
Thus $c_i$ in the proof names a cell value and needs no copy.
For normalized input the unit is fixed, and the two indices and a
finite control state suffice.
\end{proof}

This count concerns values retained between array updates. A machine
with separate multiplication and subtraction may use a temporary for
the product. For general input, the supplied scalar $u$ can be read from
$A[0]$ after the initial assignment. The register model of
Theorem~\ref{thm:main} counts the supplied scalar separately.

\begin{example}\label{ex:small}
Let $n=6$ and $F=1+2x+3x^2+4x^3+5x^4+6x^5$. The five nonconstant
cells evolve as follows. In the row labelled ``End of forward pass'' all five entries represent
stored factors.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
State & $A[1]$ & $A[2]$ & $A[3]$ & $A[4]$ & $A[5]$\\
\midrule
Input & 2&3&4&5&6\\
After forward step 1 &2&$-1$&$-2$&$-3$&$-4$\\
End of forward pass &2&$-1$&$-2$&$-4$&$-6$\\
After backward steps 5 through 3 &2&$-1$&2&4&6\\
After backward step 2 &2&1&2&4&8\\
Output &$-2$&1&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
At backward step 2 only degree 5 changes before the sign change in
cell 2. Updating degree 4 would incorrectly subtract $(-1)^2$.
The final answer is $(1-x)^2$, as expected from the expansion of
$(1-x)^{-2}$.
\end{example}

\paragraph{Relation to the power product recurrences.}
With positive column indices and zeros to the left of the diagonal,
the forward array of~\cite[eq.~(3.8)]{gk} satisfies
$B_{i+1,j}=B_{i,j}-B_{i,i}B_{i,j-i}$ for $j>i$.
Start with $B_{1,j}=[x^j]F$. Then $B_{i,i}=c_i$ by~\eqref{eq:fwd}.
For the expansion of the reciprocal, the other array
in~\cite[eq.~(2.5)]{gk} satisfies
$D_{i+1,j}=D_{i,j}-D_{i,i}D_{i+1,j-i}$.
Here $D_{i,i}=-c_i$. Solving for $D_{i,j}$ recovers the backward
step. Algorithm~1 stores the diagonal and the live part of one row
in the same array.

\begin{corollary}[Replacement of the divisor]\label{cor:div}
Given disjoint arrays $A,B$ of length $n$ with $B(0)$ a unit and
$B(0)^{-1}$ supplied or obtained by one scalar inversion, one may leave $A$ unchanged and replace $B$ by $A/B\bmod x^n$ in $O(n^2)$
operations with constant auxiliary storage.
\end{corollary}
\begin{proof}
Invert $B$ as above. For $j=n-1,\ldots,0$ accumulate
$\sum_{i=0}^j A[i]B[j-i]$ in a temporary and write it into $B[j]$.
All needed indices of $B$ are at most $j$ and hence still hold the
reciprocal. There is no unit condition on $A(0)$.
\end{proof}
This is the divisor-overwrite variant discussed in the concluding
chapter of~\cite{gren}.

\section{Cancelling a block at a time}\label{sec:block}

The elementary construction eliminates the next coefficient by
multiplication by a factor of constant term one. Consider instead
a residual which is already one modulo $x^s$. Its next $s$ coefficients
form a polynomial $C$ of degree less than $s$. Since $(x^sC)^2$ is
zero modulo $x^{2s}$, multiplying by $1-x^sC$ eliminates all of
them. This is the reason for using powers of two.

For a polynomial $P$ write $[P]_{<v}=P\bmod x^v$. We use half-open
array intervals, with the leftmost cell corresponding to the constant
coefficient of the indicated block. At scale $s$ with $2s<n$, write
\[
        1+x^s C+x^{2s}H,\qquad C=A[s:2s),\quad H=A[2s:n).
\]
In this notation an array interval denotes the polynomial formed
from its cells. Its length is known even if its high coefficients vanish.
The entire forward update follows from
\begin{equation}\label{eq:block}
 (1+x^sC+x^{2s}H)(1-x^sC)
       =1+x^{2s}\bigl(H-x^sCH-C^2\bigr).
\end{equation}
Once the terms of degrees $s$ through $2s-1$ have vanished, leaving
$C$ in its original cells records the entire factor $1-x^sC$.
In the opposite direction we multiply
only the factors at scales strictly larger than $s$ before using $C$.
That partial product has the form $1+x^{2s}H$. Consequently
\begin{equation}\label{eq:reverse}
 (1+x^{2s}H)(1-x^sC)
       =1-x^sC+x^{2s}(H-x^sCH).
\end{equation}
In particular no square is subtracted in the reverse pass.

\begin{center}
\begin{minipage}{0.95\linewidth}
\hrule\smallskip
\textbf{Algorithm 2.} Block reciprocal, with the normalization of
Section~\ref{sec:intro}.
\smallskip\hrule\smallskip
\begin{tabbing}
\hspace{1.5em}\=\hspace{1.5em}\=\hspace{1.5em}\=\kill
\textbf{for} powers of two $s<n$, in increasing order \textbf{do}\\
\> \textbf{if} $2s<n$ \textbf{then}, with $t=n-2s$\\
\>\> $H\gets[H-x^sCH]_{<t}$\\
\>\> $H\gets[H-C^2]_{<t}$\\[3pt]
\textbf{for} powers of two $s<n$, in decreasing order \textbf{do}\\
\> \textbf{if} $2s<n$ \textbf{then} $H\gets[H-x^sCH]_{<n-2s}$\\
\> Negate the cells in $A[s:\min(2s,n))$.
\end{tabbing}
\hrule
\end{minipage}
\end{center}

\begin{lemma}\label{lem:block}
Assume each indicated update of $H$ preserves every cell outside
its target on return, including $C$ and all earlier stored factors. At the end of
Algorithm~2, cells $1$ through $n-1$ contain the corresponding
coefficients of $F^{-1}$. Cell zero still contains $u$.
\end{lemma}
\begin{proof}
Before each forward step, the product of $F$ with the previously
recorded factors is one modulo $x^s$, and its coefficients from $s$
onwards are in the suffix of the array. This holds for $s=1$.
Equation~\eqref{eq:block} gives the invariant for $2s$. The order of
the two assignments matters, since the product $CH$ uses the old $H$.
If $s<n\le2s$, the last block has length $n-s$ and the product
is already one modulo $x^n$ after formal cancellation. No tail needs
to be written.

Thus the product of all recorded factors is $F^{-1}$. The largest
block is simply negated on the way back. For smaller blocks
\eqref{eq:reverse} constructs the successive partial products in
their final coefficient locations. The next stored block lies at
smaller indices and is unaffected. For $n=1$ both passes are empty.
\end{proof}

\paragraph{The same six coefficients in blocks.}
Return to Example~\ref{ex:small}. The first forward step gives
$1-x^2-2x^3-3x^4-4x^5$ modulo $x^6$. At $s=2$ we have
$C=-1-2x$ and $H=-3-4x$. The term $x^2CH$ vanishes at tail
precision two, so the new tail is
\[
             [-3-4x-(-1-2x)^2]_{<2}=-4-8x .
\]
Thus the nonconstant cells now read $(2,-1,-2,-4,-8)$.
The last entry differs from the $-6$ in the scalar table because
the recorded factors are different. On the return pass we negate
the last two blocks, obtaining $(2,1,2,4,8)$. At $s=1$ the tail
becomes $[(1-2x)(1+2x+4x^2+8x^3)]_{<4}=1$. Negating the remaining
entry gives the same reciprocal $1-2x+x^2$.

\subsection{Updating a tail from its high end}\label{sec:tail}

For two length-$s$ polynomials define $\operatorname{lo}_s(P)$ and
$\operatorname{hi}_s(P)$ on their product $P$ by
\[
 P=\operatorname{lo}_s(P)+x^s\operatorname{hi}_s(P),\qquad
 \deg\operatorname{lo}_s(P),\ \deg\operatorname{hi}_s(P)<s .
\]
The high half includes a final zero. A \emph{cumulative half-product}
subtracts either half from a third length-$s$ range, preserving
both operands and every cell outside the target on return. All three
intervals are disjoint. The initial target may contain arbitrary values. A routine
that adds instead can be used by negating the target before and after
the call.

Write $H=\sum_{j\ge0} x^{js}H_j$ with blocks of length $s$, except
possibly the last. Put $H_j=0$ for negative $j$. In decreasing order
of $j$ subtract from $H_j$ the sum
\begin{equation}\label{eq:tail}
 \operatorname{lo}_s(CH_{j-1})+
 \operatorname{hi}_s(CH_{j-2}).
\end{equation}
Indeed, the first term comes from the block that starts at the
target after shifting by $s$. The second is the overflow from the
preceding block. If the target is short, use only its length in each
half. All nonempty source blocks have full length, occur strictly
earlier in the array, and still have their old values.

For example, if $n=23$ and $s=4$, the tail has lengths $4,4,4,3$.
Its last three cells receive the first three coefficients of
$\operatorname{lo}_4(CH_2)$ and $\operatorname{hi}_4(CH_1)$.
After this update, $H_2$ can safely be overwritten. A forward traversal
would risk using its new value instead.

\section{Clipping products and accounting for all scales}\label{sec:cost}

Even when the operand lengths are powers of two, the available
target lengths need not be. We next show how to respect these
lengths without making any extra promise about multiplication of
unequal sizes.

We shall call a length \emph{dyadic} if it is a positive power of two.
Suppose a disjoint cumulative half-product of dyadic length $b$ costs
at most $M(b)$ operations. We may budget at least $3b$ for such a call,
which also covers scalar updates. No monotonicity of $M$ is required.
Write
\begin{equation}\label{eq:dyadic}
 \mathcal D(v)=\sum_{\substack{b\le v\\ b\text{ a power of two}}}
                         \frac{v}{b}M(b).
\end{equation}
Throughout this section sums over block lengths are over powers of two.
A useful bound is
\begin{equation}\label{eq:sumD}
 \sum_{w\le v}\mathcal D(w)
  =\sum_{b\le v}\frac{M(b)}{b}\sum_{b\le w\le v}w
  \ \le\ 2\mathcal D(v).
\end{equation}

The sum $\mathcal D(v)$ pays for $v/b$ products at each width $b$.
The inequality above is what permits a short target at each
scale without introducing another logarithmic factor.

\begin{lemma}[Short targets]\label{lem:prefix}
Let $A,B$ be disjoint length-$s$ operands, $s$ a power of two.
A prefix of the low half, the high half, or the entire product
can be subtracted from a disjoint target of exactly the requested
length in $O(\mathcal D(s))$ operations. The operands are restored.
Outside the half-product routine only a constant number of registers is
needed.
\end{lemma}
\begin{proof}
Write $s=2h$, $A=A_0+x^h A_1$ and $B=B_0+x^h B_1$.
Set $P=A_0B_0$, $Q=A_1B_1$, $U=A_0B_1$ and $V=A_1B_0$.
In this proof write $L$ and $H$ for the low and high halves at
width $h$. Expanding $P+x^h(U+V)+x^{2h}Q$ gives the following
four consecutive blocks, each of length $h$.
\[
\begin{array}{c|cc}
 & \text{first block} & \text{second block}\\ \hline
 \operatorname{lo}_s(AB) & L(P) & H(P)+L(U)+L(V)\\
 \operatorname{hi}_s(AB) & L(Q)+H(U)+H(V) & H(Q)
\end{array}
\]
For a request of length $\ell\le s$, take the first $\min(\ell,h)$
entries of the first block in its row, then the first
$\max(0,\ell-h)$ entries of the second. For each summand, subtract
directly into the indicated part of the target. Omit empty requests
and use a half-product call whenever the requested half is complete.
Partial requests recur at width $h$. At width one every request is
empty or complete. Each subcall restores its operands, so the next
summand reads the same data. This proves correctness by induction.

\emph{Why pair the rows?} A single block in the table can contain
three summands. Charging three recursive calls at every level would
give too large a bound when $M$ is nearly linear. Instead let
$T_-(s,\ell)$ and $T_+(s,\ell)$ be the worst-case costs of the two rows for
the same prefix length and put
\[
  B_s=\max_{0\le\ell\le s}
        \bigl(T_-(s,\ell)+T_+(s,\ell)\bigr).
\]
We pair the costs only for analysis. The algorithm executes just the
requested row. For $0<\ell\le h$, the two entries of the first column contain
two low and two high requests of length $\ell$, at a cost of at
most $2B_h$. For $h<\ell<s$, the complete first column costs at most
$4M(h)$, and the second column contains two requests of each kind
of length $\ell-h$. At $\ell=s$ the cost of both complete halves is
at most $2M(s)$. Hence
\[
 B_1\le2M(1),\qquad
 B_s\le 2B_h+4M(h)+2M(s).
\]
Unrolling this inequality gives $B_s\le4\mathcal D(s)$, since each
width $b$ contributes at most $2(s/b)M(b)$ from each of the last
two terms. A prefix of the entire product splits at degree $s$ into
at most two half requests.

For storage, a call has at most four children and every recursive
prefix call halves the width. Keep the initial request, the depth,
one base-four digit per child choice packed into a single word, and
a cursor for the next child. On returning, remove the last digit and
recover the parent request by following the remaining digits from the
root. The removed digit identifies where to resume. The depth tells
us how many digits to read even when some are zero. A path of
$\log_2 s$ digits takes at most $2\log_2 s$ bits. Reconstructing a
request uses a fixed number of indices and no ring arithmetic.
\end{proof}

\begin{lemma}[A square with only one copy of the input]\label{lem:square}
For a length-$s$ block $C$ with $s$ a power of two and a disjoint target of length
$0\le \ell\le2s$, one can subtract $[C^2]_{<\ell}$ in
$O(\mathcal D(s))$ operations using the same half-products.
The extra registers outside the half-product routine are constant.
\end{lemma}
\begin{proof}
A disjoint product routine cannot simply be called with both inputs
equal to $C$. For $s=2h$, split $C=C_0+x^h C_1$ and use
\[
 C^2=C_0^2+2x^hC_0C_1+x^{2h}C_1^2 .
\]
The cross product has disjoint operands. Subtract it twice,
so the formula is valid also in characteristic two. Continue the
splitting on each square until a single coefficient is reached.

A subcall at offset $d$ with padded length $m$ contributes to the first
$\min(m,\max(0,\ell-d))$ entries of its own output interval.
For the two squares and the two copies of the cross, the offsets
relative to the parent are $0,2h,h,h$, respectively. Skip empty
requests. A square of width one subtracts its scalar square if the
target is nonempty. A cross uses the whole-product prefix routine of
Lemma~\ref{lem:prefix}. These calls may overlap in their targets,
but each accumulates into the existing values. They can be visited
depth first using the path representation just described. The
square and prefix traversals can each retain a constant number of
words while one invokes the other.

To count the work, group the calls by width, irrespective of visit
order. A square of width $w$ starting at input offset $p$ has its
cross at output offset $2p+w/2$ with padded length $w$. At this width
the possible values of $p$ are $0,w,\ldots,s-w$. The cross intervals
are disjoint, so at most one meets the right boundary of the target
in its interior. For a complete cross each copy costs two half-products
of width $w/2$. The total cost of all complete crosses is bounded by
\[
     4\sum_{2\le w\le s}\frac{s}{w}M(w/2)\le2\mathcal D(s).
\]
The partial crosses cost $O(\sum_{2\le w\le s}\mathcal D(w/2))$,
which is $O(\mathcal D(s))$ by~\eqref{eq:sumD}. The scalar leaves
cost $O(s)$.
\end{proof}

\begin{proposition}[Reduction to half-products]\label{prop:reduction}
With the above primitives, one-array inversion takes
$O(\mathcal D(n))$ operations and only a constant number of
registers in addition to the workspace of one half-product call.
\end{proposition}
\begin{proof}
At scale $s$, the complete targets in~\eqref{eq:tail} cost
$O((n/s)M(s))$ on the two passes combined. Only the highest target
can be incomplete. If $2s<n$, only the first $\min(n-2s,2s)$ tail
cells are used for the square, since $C^2$ has no term of degree
$2s$ or higher. At $2s\ge n$ no square is computed.
The partial target and the square together cost
$O(\mathcal D(s))$ by Lemmas~\ref{lem:prefix} and~\ref{lem:square}.
Summing the complete costs gives $O(\mathcal D(n))$ by definition.
The other costs have the same bound by~\eqref{eq:sumD}.
The linear cost of scaling and negating is absorbed. The scale is
doubled on the way up and halved on the way down. All traversals
outside the primitive use boundedly many counters and no stack.
\end{proof}

For $M(b)=O(b^p)$ with fixed $p>1$, a geometric sum gives
$\mathcal D(n)=O(n^p)$. If $M(b)=O(b\,\Phi(b))$ with $\Phi$
nondecreasing, then $\mathcal D(n)=O(n(1+\log n)\Phi(n))$.
Indeed, the first sum is bounded by a constant times
$n\sum_{i=0}^{\lfloor\log_2 n\rfloor}2^{i(p-1)}$, whose last term
dominates up to a constant depending on $p$. In the second sum
each width costs at most a constant times $n\Phi(n)$.

\section{A uniform subquadratic algorithm over a ring}\label{sec:kar}

We give the multiplication details to account for both the coefficient
registers and the indices. The essential algebra in the full product
is the accumulating Karatsuba transformation of
\cite[Algorithm~4.1.1]{gren}. A padded output makes its endpoints
particularly simple.

\subsection{An accumulating full product}

\begin{lemma}\label{lem:full}
For disjoint operands of length $s$ and a disjoint target $Z$ of
length $2s$, where $s$ is a power of two, the assignment
$Z\gets Z+\sigma AB$, $\sigma\in\{1,-1\}$, can be performed in
$O(s^{\log_2 3})$ ring operations with constant auxiliary space.
Both operands and the last cell of $Z$ have their original values
on return.
\end{lemma}
\begin{proof}
At $s=1$ change only $Z[0]$. Otherwise put $s=2h$, $Y=x^h$, and
write $A=A_0+YA_1$, $B=B_0+YB_1$ with halves of length $h$.
For $P_i=A_iB_i$ we have
\begin{equation}\label{eq:kar}
 AB=(1+Y)(P_0+YP_1)-Y(A_0-A_1)(B_0-B_1).
\end{equation}
Let $S$ denote multiplication by $Y$ on the target modulo $x^{2s}$.
If we simply added the two products and then multiplied the target
by $I+S$, we would also multiply its old contents by $I+S$. To cancel
this unwanted effect we first apply $(I+S)^{-1}$, which exists
because $S^4=0$. For an arbitrary initial target $Z$ use the following operations in order.
\begin{enumerate}
\item Apply $(I+S)^{-1}$ by replacing $Z[j]$ by $Z[j]-Z[j-h]$
for $j=h,\ldots,2s-1$ in increasing order. Indeed, if $Z'$ is
the desired result, then $Z'[j]=Z[j]-Z'[j-h]$.
\item Accumulate $\sigma P_0$ and $\sigma P_1$ in length-$2h$
targets starting at offsets 0 and $h$, respectively. The targets
overlap, but each call adds to whatever it finds.
\item Apply $I+S$ by replacing $Z[j]$ by $Z[j]+Z[j-h]$ for
$j=2s-1,\ldots,h$ in decreasing order. The original target has
now been restored with the first summand of~\eqref{eq:kar} added
with sign $\sigma$.
\item Replace the two low input halves by $A_0-A_1$ and $B_0-B_1$.
Accumulate their product with sign $-\sigma$ into the length-$2h$
target at offset $h$. Add the high halves back to the low halves.
\end{enumerate}
The recursive calls use disjoint input and output ranges within
each call. Induction and~\eqref{eq:kar} prove the assignment. The top
cell of $Z$ is restored since $\deg(AB)\le2s-2$. The cost satisfies
$T(s)=3T(s/2)+O(s)$, giving the stated bound.

For the space claim, a conventional recursive implementation would
keep a stack of return addresses. We describe how to avoid it.
Store the current three starting offsets, the current size, the sign,
an entry or return flag and a base-four integer recording the path.
The empty path is zero. Append digit $d$ by $p\gets4p+d$ and remove
it by $p\gets\lfloor p/4\rfloor$. Relative to the parent the three
calls have the following offsets and signs.
\begin{center}
\begin{tabular}{@{}clrrrr@{}}
\toprule
Digit & Product & $A$ & $B$ & $Z$ & Sign\\
\midrule
1 & $A_0 B_0$ &0&0&0&$\sigma$\\
2 & $A_1 B_1$ &$h$&$h$&$h$&$\sigma$\\
3 & $(A_0-A_1)(B_0-B_1)$ &0&0&$h$&$-\sigma$\\
\bottomrule
\end{tabular}
\end{center}
On a return the current size is $h$. The last digit gives both the
offsets to subtract and the sign change to undo. Doubling the size
recovers the parent. After digit 1 move to the second call. After
digit 2 perform step 3 and prepare the differences for the third call.
After digit 3 restore the operands and return. No loop index or ring
value needs to survive across a call. The path has at most
$\log_2 s$ digits for an initial size $s$, hence value less than
$s^2$ for $s>1$. The paths and offsets fit in a constant number of
index words.
\end{proof}

\subsection{Producing just one half}

\begin{lemma}\label{lem:halves}
A low or high cumulative half-product of dyadic length $s$ over $R$
uses the same operation and space bounds as Lemma~\ref{lem:full}
with a target of length exactly $s$. Both operands are restored.
For the high half the last target cell is unchanged because the
corresponding product coefficient is zero.
\end{lemma}
\begin{proof}
Put $s=2h$ and use the same input splitting. With
$U=A_0B_1$ and $V=A_1B_0$, direct expansion gives
\begin{align*}
 \operatorname{lo}_s(AB)&=A_0B_0+
     x^h\bigl(\operatorname{lo}_h(U)+\operatorname{lo}_h(V)\bigr),\\
 \operatorname{hi}_s(AB)&=A_1B_1+
     \operatorname{hi}_h(U)+\operatorname{hi}_h(V).
\end{align*}
The first product in each line is full, with its padding, and fits in
the $s$ target cells. The two smaller calls have the same type as
their parent. At size one the low product is scalar and the high
product is zero. Thus the cost is bounded by
$2T_{\rm half}(s/2)+O(s^{\log_2 3})$ at each split. The ratio of
successive level costs is $2/3$, giving $O(s^{\log_2 3})$ in all.

Visit the full product and the two smaller half-products depth
first. A call on a low half sends both smaller calls to the upper
$h$ cells of its target. A call on a high half sends them to the
lower $h$ cells. The two children select opposite input halves.
These rules determine every subrange from its parent and the child
number. We can therefore replay the path as in Lemma~\ref{lem:prefix}.
The full product has its own bounded controller from
Lemma~\ref{lem:full}.

To bound the combined path, consider a request of initial width $s$.
A square passes to squares or whole products of half its width.
A whole product may split once at its own width into half requests.
A clipped half passes to smaller halves, and a complete half to
smaller halves and a full product. Dispatch complete requests
directly, and let the full product use its own controller. Thus
at most two edges are needed to halve the width, with at most
one further edge at width one. The path has length at most
$2\log_2 s+1$. Since no request has more than four children, the
packed path is less than $4^{2\log_2 s+1}=4s^4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use Lemma~\ref{lem:halves} in Proposition~\ref{prop:reduction} with
$M(b)=O(b^{\log_2 3})$. The geometric bound after the proposition
gives the claimed cost. All subroutines have been scheduled with
constant auxiliary space. The normalization in Section~\ref{sec:intro}
completes the proof for general units.
\end{proof}

\section{A circuit reduction over the rationals}\label{sec:circuits}

Suppose we have a small circuit for multiplication. Evaluating it
with a fresh cell for each gate could require more space than our
entire array. We shall use some of the input cells for intermediate
results, even though we need those inputs again. The point is to
recover their exact contents after each use. Unlike the uniform
controller of Section~\ref{sec:kar}, the circuit program constructed
below may depend on the precision $n$.

\begin{theorem}[Transfer of a multiplication bound]\label{thm:transfer}
Let $\Phi$ be a nondecreasing function on the positive integers with
$\Phi(s)\ge1$. Suppose there is a constant $K\ge1$ such that, for each
$s\ge1$, a division-free arithmetic circuit over $\mathbb Q$ with at
most $Ks\Phi(s)$ gates computes all $2s-1$ coefficients of the product
of two length-$s$ inputs. For every $n\ge1$ there is a fixed rational
arithmetic program that overwrites $f$ by $f^{-1}\bmod x^n$ using
\[
                O\bigl(Kn(1+\log_2 n)\Phi(n)\bigr)
\]
operations and $O(1)$ extra rational registers, with the scalar
convention of Theorem~\ref{thm:main}. The implied constant is absolute.
\end{theorem}

Circuit gates here are binary additions, subtractions and
multiplications with rational literals allowed. The program has
fixed addresses and can be unrolled. We do not count the cost of
synthesizing it, or the bits of a literal. The resulting time and
space bounds refer to exact arithmetic.

\subsection{Using occupied cells as temporary storage}

A \emph{borrowed register} starts with an arbitrary value that must
be restored. Morrison Orozco, Sheffield and
Williams~\cite[Theorem~4.3 and Corollary~4.7]{cat} study this
catalytic use of space for circuits of bounded multiplicative depth
and for polynomial multiplication. We need a precise register count
for a bilinear map, even when the original circuit has large
multiplicative depth.

Consider a single product. With fixed but unknown offsets $a,b,c$
we might obtain $E(x,y)=(x+a)(y+b)+c$ in place of $xy$. Then
\[
          E(x,y)-E(x,0)-E(0,y)+E(0,0)=xy .
\]
This calculation relies on using the same offsets in all four trials.
The next lemma shows how to arrange that and why the same subtraction
works for a whole circuit.

\begin{lemma}\label{lem:borrow}
Let $B(X,Y)$ be a bilinear map over $\mathbb Q$ computed by a division-free
circuit of size $W$ with $t$ outputs. One can add a
fixed scalar multiple of its output to a disjoint target using
at most $128W+8t$ operations, $3W$ borrowed registers and $O(1)$ further
scalar registers. Both inputs, the target and the borrowed registers
occupy mutually disjoint ranges, or disjoint sets of addresses.
\end{lemma}
\begin{proof}
\emph{Which parts of a gate matter?}
Temporarily replace the inputs by $aX,bY$ with indeterminates $a,b$.
The output is $abB(X,Y)$ by bilinearity. Equality of the circuit and
the map on rational inputs suffices, since a polynomial vanishing on
all rational inputs is zero. At each gate keep only the coefficients
of $1,a,b,ab$. Equivalently, work modulo $(a^2,b^2)$. No discarded
term can contribute to a later coefficient of $ab$.

Write the four coefficients of a wire $v$ as
$v_{00},v_{10},v_{01},v_{11}$. Sums and differences act componentwise.
For a product $w=uv$ the nonconstant coefficients are
\begin{align*}
 w_{10}&=u_{00}v_{10}+u_{10}v_{00},\\
 w_{01}&=u_{00}v_{01}+u_{01}v_{00},\\
 w_{11}&=u_{00}v_{11}+u_{11}v_{00}+u_{10}v_{01}+u_{01}v_{10}.
\end{align*}
Every constant coefficient depends only on the circuit and can be
included as a rational literal. The other three coefficients require
three cells per binary gate. Input wires and literals use no borrowed
cells.

\emph{What happens in occupied cells?}
Visit the gates in topological order. Add each of the three displayed
components, evaluated from the current predecessor cells, to its own
cell. Use the corresponding componentwise rule for a sum or difference.
Fix the initial contents of all borrowed cells. We claim that after
each gate its three cells have the form
\[
 w_{10}+c_1,\qquad w_{01}+c_2,\qquad
 w_{11}+L_1(X)+L_2(Y)+c_3,
\]
where the $c_i$ are independent of the trial inputs and the $L_i$ are
linear forms. Input wires have this form with zero errors. The
claim is preserved by additions, subtractions and multiplication by
a fixed constant. In the mixed component the only other products
are of the form
\[
 (u_{10}+d)(v_{01}+e)
 =u_{10}v_{01}+e u_{10}+d v_{01}+de
\]
or the same expression with the roles reversed. The error has no
mixed term. Adding the old value of a destination cell changes only
its constant error, completing the induction.

\emph{How can the offsets be held fixed?}
Add the scaled mixed outputs to the target. In reverse topological
order subtract exactly the expressions used in the forward visits.
At each subtraction all predecessors still have their forward values.
All borrowed cells are therefore restored. Only the output additions
read the target, whose values never feed a simulated gate.

Write $E(X,Y)$ for the unscaled vector of mixed outputs before
restoration. The induction gives $E(X,Y)=B(X,Y)+L_1(X)+L_2(Y)+c$.
Run four trials, incorporating the desired scalar into the signs in
\begin{equation}\label{eq:polar}
             E(X,Y)-E(X,0)-E(0,Y)+E(0,0)=B(X,Y).
\end{equation}
For a zero argument substitute literal zeros on input reads. Leave the
actual inputs untouched. Even if the borrowed contents depend on the
original operands, all four trials start with the very same contents.

\emph{Cost.} At a product gate the two linear expressions cost three
operations each and the mixed expression costs seven. Including three
cell updates gives at most $16$ operations per gate per traversal.
The other gates cost less. A running sum and the temporaries for one
product can be reused. The two traversals and the scaled output
additions in each of four trials cost at most
$4(2\cdot16W+2t)=128W+8t$ operations.
\end{proof}

\subsection{Fitting the computation inside the operands}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
It suffices by Proposition~\ref{prop:reduction} to accumulate either
half of a dyadic length-$s$ product in $O(Ks\Phi(s))$ operations.
Let $X,Y,Z$ be the disjoint length-$s$ operand and target ranges.
Put $P(s)=\lceil K\Phi(s)\rceil$, so $1\le P(s)\le 2K\Phi(s)$.

\paragraph{Choosing a block size.}
If $s<4P(s)$, accumulate the required coefficients directly, one
product at a time. Even allowing three operations per pair, this costs
at most $3s^2<12sP(s)$ operations and needs constant extra storage.
We make this choice separately at every length. Even if the direct
case occurs infinitely often, its bound is uniform in $s$. Thus
we need no assumption that $\Phi(s)=o(s)$.

Otherwise let $b$ be the least power of two at least $4P(s)$.
Since $s$ is a power of two, $b\le s$ and $t=s/b$ is an integer.
We have $4P(s)\le b<8P(s)$. Choose a length-$t$ circuit with
$W\le tP(t)$ gates. The key space inequality is
\begin{equation}\label{eq:fit}
       3W\le 3tP(t)\le 3tP(s)\le (b-1)t.
\end{equation}
Thus the blocks of $X$ after its first block already supply every
borrowed cell required by Lemma~\ref{lem:borrow}.

\paragraph{One probe.}
Write $X(x)=\sum_{i=0}^{b-1}x^{it}X_i(x)$ with $\deg X_i<t$.
Introduce a new variable $T$ and put
$\widehat X(T)=\sum_i X_i(x)T^i$, and similarly for $Y$.
Use $2b-1$ distinct rational points $r$, one at a time.
At a point $r$, add $r^i X_i$ to $X_0$ for each $i>0$,
and do the same for $Y$. The resulting two first blocks contain
$\widehat X(r)$ and $\widehat Y(r)$. These additions can be
undone once all uses of the probe have finished.

\paragraph{Where the two halves go.}
Write $\ell_r(T)=\sum_j\lambda_j T^j$ for this point's Lagrange
cardinal polynomial, setting $\lambda_j=0$ outside $0\le j\le2b-2$.
The product in $T$ has degree at most $2b-2$. Interpolation and
the substitution $T=x^t$ therefore give
\[
             X(x)Y(x)=\sum_r\ell_r(x^t)\,
                        \widehat X(r)\widehat Y(r).
\]
For the current point write $Q=\widehat X(r)\widehat Y(r)$.
The contribution to global block $j$ is
\begin{equation}\label{eq:scatter}
      \lambda_j\operatorname{lo}_t(Q)
            +\lambda_{j-1}\operatorname{hi}_t(Q).
\end{equation}
For a low target take $j=0,\ldots,b-1$, and for a high target
$j=b,\ldots,2b-1$. This accounts for the overlap between consecutive
shifted products. We handle the two terms separately without
materializing $Q$.

\paragraph{Distributing one vector.}
Reindex the chosen $b$ target blocks locally as $Z_0,\ldots,Z_{b-1}$.
For either term of~\eqref{eq:scatter}, let $V$ be the corresponding
half and $w_j$ its desired weights, including the accumulation sign.
Skip zero weight vectors. Otherwise choose $p$ with $w_p\ne0$ and
perform the following changes.
\begin{enumerate}
\item For $j\ne p$, subtract $(w_j/w_p)Z_p$ from $Z_j$.
\item Add $w_p V$ to $Z_p$ using Lemma~\ref{lem:borrow}, applied
to the bilinear map giving the desired half.
\item For $j\ne p$, add $(w_j/w_p)Z_p$ to $Z_j$ using the updated
pivot block.
\end{enumerate}
For $j\ne p$ the new block is
\[
 Z_j-(w_j/w_p)Z_p+(w_j/w_p)(Z_p+w_pV)=Z_j+w_jV.
\]
The old pivot cancels and all the initial target data survive. This is
the accumulating interpolation principle used in fast bilinear
algorithms, cf.~\cite[Sections~3--4]{dg}.

\paragraph{Register count and total cost.}
Selecting either half of the length-$t$ product uses the same
$W$ gates. For the high half, supply a literal zero for the last
coefficient. In step 2 the input wires read only $X_0,Y_0$. The gate
updates read and write the borrowed cells, and the output
additions accumulate into $Z_p$. The cells in~\eqref{eq:fit} are disjoint
from all three blocks. Their restoration lets us reuse them for
the other half and then undo the changes to $X_0,Y_0$.

Forming and undoing both evaluations costs at most $8(b-1)t$
operations per point. The two distributions, excluding their circuit
calls, cost at most another $8(b-1)t$. Counting the two calls gives
\[
 16(b-1)t+2(128W+8t)=16s+256W\le(16+256/3)s<102s,
\]
where we used $3W\le (b-1)t$. The $2b-1$ probes therefore cost at
most $204bs\le1632sP(s)$. This last bound also covers the direct
case. All addresses, interpolation weights and pivot ratios are
constants fixed before the input arrives.

Finally, substitute $M(s)=1632sP(s)$ in~\eqref{eq:dyadic}. Only
widths $s\le n$ occur, so
\[
 \mathcal D(n)\le 1632n(1+\lfloor\log_2 n\rfloor)P(n).
\]
Proposition~\ref{prop:reduction} and $P(n)\le 2K\Phi(n)$ give the
claim. Each call reuses the same constant number of temporaries.
\end{proof}

\begin{corollary}\label{cor:q}
Put $L(n)=1+\log_2 n$. Over $\mathbb Q$ the nonuniform one-array
problem has an arithmetic bound of $O(n L(n)^2\log(2+L(n)))$
with constant extra scalar storage. With the integral convolution
bound stated in~\cite{oai}, the bound becomes
$O_\varepsilon(n L(n)^{3/2+\varepsilon})$ for each fixed
$\varepsilon>0$.
\end{corollary}
\begin{proof}
Cantor and Kaltofen~\cite{ck} give a bilinear algorithm over
arbitrary algebras using $O(s\log s\log\log s)$ additions and
subtractions and $O(s\log s)$ multiplications. At a fixed length
over $\mathbb Q$ this gives a division-free circuit. Take
$\Phi(s)=L(s)\log_2(2+L(s))$ in Theorem~\ref{thm:transfer},
increasing $K$ to cover the finitely many small lengths.

For the second bound, the external theorem
\texttt{integralConvolutionBound} in~\cite{oai} gives, for each
fixed $\alpha>1/2$, one constant $C_\alpha$ valid at every positive
length. The integer circuit uses at most $C_\alpha sL(s)^\alpha$
binary arithmetic gates. Input and literal gates are free.
All $2s-1$ outputs satisfy formal polynomial identities over
$\mathbb Z$. Map the integer coefficients into $\mathbb Q$ and
evaluate at the rational inputs. This preserves the identities and
the number of binary operations. With $\alpha=1/2+\varepsilon$,
Theorem~\ref{thm:transfer} introduces one additional factor $L(n)$,
giving the stated exponent. The constant is allowed to depend on
$\varepsilon$, so the endpoint $\varepsilon=0$ does not follow.
\end{proof}

Theorem~\ref{thm:main} uses neither of these multiplication results.
The transfer argument leaves open how close a uniform one-array
algorithm can come to the cost of unconstrained multiplication.

\subsection*{Correspondence with the formal development}
The code uses coefficient functions to state the invariant. To see
precisely what is certified, let $f$ be the original array and $g$
the first $n$ cells on return. The terminal assertion in both models is
\[
    \sum_{i=0}^j f_i g_{j-i} =
    \begin{cases}1& j=0,\\0&0<j<n.\end{cases}
\]
The occurrence of $f$ in the specification does not give the program
a read-only copy. The recurrence in Section~\ref{sec:intro} identifies
$g$ uniquely.

For Proposition~\ref{prop:scalar}, \texttt{OneArray.next} reads the
factor directly from cell $i$. Its state consists of the array and a
program counter, with $u$ a fixed parameter. For any number of
transitions, \texttt{OneArray.execution\_bounds} proves that the array
still has length $n$ and the control state can be recovered from one of
eight tags and two integers less than $n$. Taking $u=1$ gives the
normalized case. The storage observation above follows by inspecting
these transitions. It makes no claim about compiler allocation.

In the Lean~4 development~\cite{cheunglean}, the following declarations are
in the namespace \texttt{OneArray.FiniteMemory}.
\begin{itemize}
\item \texttt{uniform} takes an $n$-cell input and a scalar satisfying
$uf_0=1$. It proves termination, the coefficient assertion, a bound
of $4330n^{\log_2 3}$ on charged arithmetic and the controller
invariants at each step. The formal driver may visit an empty scale
$s=n$ when $n$ is dyadic. Such a visit changes no coefficient.
\item \texttt{transfer} gives a program for each precision before
quantifying over the input, the supplied scalar and the three
auxiliary rational cells. Its arithmetic bound is
$215424\,KnL(n)\Phi(n)$. The constant combines a factor of $66$
in the dyadic budget, $1632$ for the half-product and $2$ for
rounding the profile. These constants are upper bounds for the
specified instructions.
\item \texttt{classical\_bound} and \texttt{integral\_bound}
take the respective multiplication estimates as explicit premises.
The conversion to rational inputs is proved for a local transcription
of the integer circuit model. The external proofs are not imported.
\end{itemize}
The bounds concern the abstract registers, the control words and
the stated arithmetic charges. They do not measure the memory used
by the Lean evaluator or the bit complexity of exact arithmetic.

A local Lean~4.34.1 run rebuilt and replayed all 62 project modules and
audited the axioms of 2,350 theorems, including generated declarations.
To inspect the six statements, open
\href{https://github.com/tech-esg-i/reciprocal/blob/v1.0.0/Paper1.lean}{\texttt{Paper1.lean}}.
The entry point is
\href{https://github.com/tech-esg-i/reciprocal/blob/v1.0.0/Submission.lean}{\texttt{Submission.lean}}.
Run \texttt{./verify.sh -{}-jobs 16} from the repository root.
Both multiplication bounds in Corollary~\ref{cor:q} remain hypotheses in Lean.

\medskip
\noindent\textit{Acknowledgment.} OpenAI's ChatGPT assisted with the algorithms and proofs,
literature search, writing, Lean formalization and verification scripts.


\begingroup
\small
\begin{thebibliography}{10}
\setlength{\itemsep}{2pt}

\bibitem{ck} D. G. Cantor and E. Kaltofen.
On fast multiplication of polynomials over arbitrary algebras.
\emph{Acta Informatica} \textbf{28} (1991), 693--701.
\doiurl{10.1007/BF01178683}.

\bibitem{cheunglean} K. Cheung.
\emph{Inverting a truncated power series in its own array}.
Lean~4 formalization, version~1.0.0, Zenodo, 2027. \doiurl{10.5281/zenodo.25934003}.
\url{https://github.com/tech-esg-i/reciprocal/tree/v1.0.0}.

\bibitem{dg} J.-G. Dumas and B. Grenet.
Fast in-place accumulation. \emph{Journal of Symbolic Computation}
\textbf{134} (2026), 102523. \doiurl{10.1016/j.jsc.2025.102523}.
Section numbers refer to \arxivref{2302.13600v7}.

\bibitem{ggm} H. Gingold, H. W. Gould and M. E. Mays.
Power product expansions.
\emph{Utilitas Mathematica} \textbf{34} (1988), 143--161.

\bibitem{gk} H. Gingold and A. Knopfmacher.
Analytic properties of power product expansions.
\emph{Canadian Journal of Mathematics} \textbf{47} (1995), 1219--1239.
\doiurl{10.4153/CJM-1995-062-9}.

\bibitem{ggr} P. Giorgi, B. Grenet and D. S. Roche.
Fast in-place algorithms for polynomial operations:
division, evaluation, interpolation. \emph{Proceedings of ISSAC 2020},
210--217. \arxivref{2002.10304v3}.

\bibitem{gren} B. Grenet.
\emph{Fast polynomial computations with space constraints}.
\arxivref{2511.11267v3}, 6 March 2026.
See in particular \href{https://arxiv.org/pdf/2511.11267v3\#page=57}{Open Problem 4.1}.

\bibitem{cat} A. Morrison Orozco, N. Sheffield and R. Williams.
\href{https://borowiecki.dev/pdf/2610.24377}{Computing faster with a full memory:
catalytic algorithms break time-space lower bounds}.
Preprint, 2026, Theorem~4.3 and Corollary~4.7.

\bibitem{oai} OpenAI.
\href{https://github.com/openai/math/blob/main/lean/docs/379.md}{Finite Fourier transforms}.
In \emph{OpenAI/math}, research results and Lean statements,
section on formal polynomial multiplication.
See also the \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/LinearAlgebra/FiniteFourier/IntegralConvolutionTheorem.lean}{integral convolution theorem},
revision \texttt{0364b3e}, and the definitions in
\texttt{IntegralGridInputs.lean}, \texttt{FixedConvolution.lean}
and \texttt{MatrixMultiplication/Model.lean}.

\end{thebibliography}
\endgroup
\end{document}